\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=23mm,vmargin=25mm]{geometry}
\usepackage{tikz}
\usetikzlibrary{positioning}
\usepackage{xcolor}
\usepackage{hyperref}
\hypersetup{pdftitle={A cubic variance bound for matching deficiency},pdfauthor={Matěj Kripner, Václav Rozhoň, Robert Šámal, Martin Šindelář, Adrián Zámečník},colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\Var}{Var}\DeclareMathOperator{\Cov}{Cov}
\newcommand{\E}{\mathbb E}\newcommand{\PP}{\mathbb P}
\title{A cubic variance bound for matching deficiency\thanks{This work was produced within the Bolzano project (\url{https://bolzano.app}), using AI systems for mathematical research and manuscript preparation. The listed authors contributed to the project and the preparation of this release. The manuscript received only limited human checking.}}
\author{Mat\v{e}j Kripner \qquad V\'aclav Rozho\v{n} \qquad Robert \v{S}\'amal\\[0.4em]
Martin \v{S}indel\'a\v{r} \qquad Adri\'an Z\'ame\v{c}n\'ik}\date{}

\definecolor{BolzanoInk}{HTML}{24445C}
\hypersetup{colorlinks=true,linkcolor=BolzanoInk,citecolor=BolzanoInk,
  urlcolor=BolzanoInk,pdfauthor={Matěj Kripner, Václav Rozhoň, Robert Šámal, Martin Šindelář, Adrián Zámečník},pdflang={en-US}}
\let\BolzanoBibliography\thebibliography
\renewcommand{\thebibliography}[1]{\BolzanoBibliography{#1}\raggedright}
\begin{document}\maketitle
\begin{abstract}
Let $M$ be a uniformly random matching of a finite graph, let
$D=\nu-\E|M|$ be its expected deficiency from a maximum matching, and let
$V=\Var(|M|)$. Kahn showed that $D$ and $V$ tend to infinity together,
proved $D=O(V^4)$ when $V$ is bounded below, and conjectured $D=O(V^3)$.
We prove $D\le41V+104V^2+64V^3$ for every graph, confirming the
conjecture, and show that the exponent is attained by connected bipartite
graphs with perfect matchings. The proof combines alternating-path
identities for monomer probabilities with the sharp estimate
$|V(G)-V(G-v)|\le1/4$.
\end{abstract}
\section{Introduction}
\subsection{Background and the source problem}
A uniformly chosen matching need not be close to a maximum matching.
The quantity $D=\nu-\E|M|$ measures this gap, whereas
$V=\Var(|M|)$ measures the fluctuations around the mean. These are different
features of a distribution: concentration alone does not generally force
its mean to approach the largest possible value. Kahn's normal law for
matchings shows that graph structure nevertheless ties them together.
The question addressed here is how large the gap can be when the
fluctuations are prescribed.

All graphs below are finite and simple; $\operatorname{Vert}(H)$ denotes
the vertex set of a graph $H$. A matching is a set of pairwise
vertex-disjoint edges, and the empty matching is included. Write $Z(G)$
for the number of matchings, $\nu(G)$ for the maximum matching size, and
\[
 \mu(G)=\E|M|,\qquad V(G)=\Var(|M|),\qquad
 D(G)=\nu(G)-\mu(G),\qquad \sigma(G)=\sqrt{V(G)},
\]
where $M$ is uniform on all matchings of $G$. In the language of the
monomer--dimer model, selected edges are dimers and uncovered vertices are
monomers. Uniform sampling is the model at dimer activity one.

The connection with normal approximation comes from the real-rootedness
theorem of Heilmann and Lieb~\cite{HL}. The polynomial
$Z_G(z)=\sum_M z^{|M|}$ has only negative real zeros. Factoring its normalized
version into linear factors represents $|M|$ in distribution as a sum of
independent Bernoulli variables. Godsil~\cite{GodsilNormal} used this
representation to study asymptotic normality; the criterion, restated in
\cite[Theorem~1.1]{Kahn}, is $V(G_n)\to\infty$.
Kahn~\cite[Theorem~1.6]{Kahn} proved that this is equivalent to
$D(G_n)\to\infty$. His quantitative argument passes through a weighted
vertex-cover parameter and gives $D=O(V^4)$ when $V$ is bounded below
\cite[Theorem~1.10 and discussion preceding (8)]{Kahn}.
He proposed the sharper comparison below.
\begin{conjecture}[Kahn, {\cite[(8)]{Kahn}}]\label{conj}
For every fixed $c>0$ there is a constant $C_c$ such that every finite simple
graph with $\sigma(G)\ge c$ satisfies $D(G)\le C_c\sigma(G)^6$.
\end{conjecture}
Kahn's Example~7.2 has $D=\Theta(V^3)$, so the proposed exponent is
already necessary among general graphs.

The lower bound on $\sigma$ is essential. The star $K_{1,m}$ has exactly
$m+1$ matchings: the empty matching and its $m$ single-edge matchings.
Its size is Bernoulli with parameter $m/(m+1)$, giving
\begin{equation}\label{star}
 D=\frac1{m+1},\qquad V=\frac{m}{(m+1)^2}.
\end{equation}
Thus $D$ and $V$ have the same small order, while $D/V^3$ diverges.
A uniform estimate must retain a lower-order term.

\subsection{Main results}
We prove Kahn's conjecture in the following uniform form.
\begin{enumerate}
\item Theorem~\ref{main} gives the uniform inequality
$D\le41V+104V^2+64V^3$, and hence Conjecture~\ref{conj}.
\item Lemma~\ref{deletion} gives
$|V(G)-V(G-v)|\le1/4$, with the same sharp constant at every common
positive dimer activity.
\item Theorem~\ref{sharp} gives $D=\Theta(V^3)$ with $V\to\infty$
for connected bipartite graphs having perfect matchings.
\end{enumerate}
The last assertion locates the sharp exponent in a more restricted class
than Kahn's original example. The universal deficiency inequality is
proved for uniform matchings; the activity-general statement concerns
the deletion lemma.

\subsection{Related work}
\emph{Matchings and the monomer--dimer model.} Matchings are a central
object of combinatorics; see Lov\'asz and Plummer~\cite{LovaszPlummer}
for the structural theory, including the Gallai--Edmonds decomposition,
and Godsil~\cite{GodsilWalks} for the matching polynomial. Heilmann and
Lieb~\cite{HL} introduced the real-rootedness of the matching polynomial
in the study of monomer--dimer systems. Uniform and weighted random
matchings are also central algorithmically: Jerrum and
Sinclair~\cite{JS} showed that the monomer--dimer Markov chain mixes
rapidly, giving approximate counting and sampling of matchings at every
positive activity.

\emph{Real-rooted distributions.} Harper~\cite{Harper} introduced the
method of writing a random variable whose generating polynomial has only
real zeros as a sum of independent Bernoulli variables, and used it to
prove asymptotic normality of Stirling numbers. Pitman~\cite{Pitman}
surveys the resulting probabilistic bounds on coefficients, means and
modes of such distributions. Michelen and Sahasrabudhe show that
central limit theorems persist when the zeros of the generating
polynomial merely avoid a neighbourhood of $1$ in a suitable
sense~\cite{MS}. The polynomial viewpoint
supplies powerful limit theorems, but does not by itself settle the
optimal comparison with deficiency.
Lebowitz, Pittel, Ruelle and Speer~\cite[Theorem~3.1]{LPRS} obtain a
normal-approximation error of order $V^{-1/2}$ for counting distributions
whose generating polynomials have zeros in the closed left half-plane.
Their framework includes matchings and more general graph-counting
models. Du, Chao and Yeh~\cite{DCY} develop sufficient normality criteria
based on coefficients, with applications to matching numbers and Laplacian
coefficients. Zhang, Brunetti and Wang~\cite{ZBW} give further criteria
for graph polynomials, including the Laplacian matching polynomial and
characteristic polynomials of positive semidefinite graph matrices.
This line of work supplies criteria for normal approximation. The present
question is the quantitative comparison between $V$ and the deficiency
$\nu-\mu$ in the uniform matching measure.

More precise estimates are available under regularity assumptions.
For a $d$-regular graph on $n$ vertices, Kahn and Kim
\cite[Theorem~1.1]{KahnKim} show, uniformly as $d\to\infty$, that each
monomer probability is asymptotic to $d^{-1/2}$ and that
$V\sim n/(4\sqrt d)$. The situation changes for linear uniform hypergraphs:
Lee~\cite[Theorem~1.4]{Lee} disproves the corresponding pointwise prediction
for every uniformity at least three. Gupta~\cite[Theorems~1.1--1.2]{Gupta}
gives quantitative bounds for the average vacancy in linear hypergraphs,
including an order-uniform $O(\log\log d/\log d)$ bound in the regular case.
These results concern degree-dependent occupancy estimates. The bound
here applies to arbitrary finite simple graphs and uses only their
matching-size variance.

A separate recent development concerns another question in Kahn's paper.
Let $F_M$ be the graph induced by the vertices uncovered by $M$, and set
$\lambda(G)=\E\nu(F_M)$. Zheng et al.\ \cite[Appendix~C.7,
Theorem~C.7.2 and Corollary~C.7.3]{FAR} construct graphs with
$V/\lambda\to\infty$, disproving the universal comparability asked for
in Kahn's Question~7.3. Their discussion also recalls Conjecture~\ref{conj},
which involves $D$ instead of $\lambda$. The cubic deficiency bound and
the failure of the variance--residual-matching comparison concern
these distinct parameter pairs.

The proof below also uses classical tools explicitly. Godsil's path-tree
identity~\cite{GodsilWalks} transfers a vertex-deletion ratio of matching
polynomials to a rooted tree; this identity is restated in
\cite[Theorem~3.1]{Lee}. Here its spectral representation yields the
variance-deletion estimate in Lemma~\ref{deletion}.
The fixed-matching estimates in Lemma~\ref{fixed} are already consequences
of Kahn's Lemma~5.1 and Corollary~4.3. Their proofs are included to keep
the argument self-contained.

\subsection{Why the cubic bound appears}
Write $p_v=\PP(v\text{ is uncovered})$ and
$h_v=\mu(G)-\mu(G-v)$. Superimposing two independent matchings decomposes
their difference into alternating paths and cycles. An odd path contributes
one signed unit to the difference of their sizes. Counting these components
gives the variance identity and the rooted relation
$\sum_v p_vh_v=2V$ in Lemma~\ref{paths}.
Truncating an even path at a root, together with the deletion estimate,
then gives
\[
 h_v\ge1-(3/2+2V)p_v.
\]
Consequently, a vertex with sufficiently small monomer probability has
$h_v\ge1/2$: deleting it lowers the mean by a definite amount.
The sum identity forces the total monomer mass of all such vertices to
be at most $4V$.

For intuition, suppose $V\ge1$ and split the vertices at a threshold of
order $V^{-1}$. On the low-probability side $L$, the preceding mass bound
and the path covariance identity control the expected number of internal
matching edges by $O(V^2)$. On the other side $H$, the endpoints of every
edge of a fixed matching have product probability of order at least
$V^{-2}$. Kahn's fixed-matching estimate bounds the sum of these products
by $4V$, so $\nu(G[H])=O(V^3)$. Counting covered vertices in $L$ finally gives
\[
 D\le\sum_{v\in L}p_v+\E|M\cap E(G[L])|+\nu(G[H]).
\]
This directly combines terms of orders $V$, $V^2$ and $V^3$.
Keeping the threshold $1/(3+4V)$ instead of its large-variance order
produces the stated polynomial for all $V\ge0$.
All monomer probabilities in this argument belong to the original graph,
including when a matching is chosen inside $G[H]$.

The sharpness construction uses a different imbalance. Two copies of
$K_{t^4,t^4+t^3}$ are joined by $t^3$ disjoint edges between their larger
parts. A perfect matching uses every joining edge, but a uniform matching
uses only $O(t)$ of them on average. This leaves deficiency of order $t^3$,
while the exact conditional distribution gives variance of order $t$.
Theorem~\ref{sharp} makes both scales precise.

Finally, the next proposition explains why a linear small-variance term
is intrinsic to a uniform reformulation of the conjecture.

\begin{proposition}\label{globalform}
An absolute bound $D(G)\le CV(G)^3$ for graphs with $V(G)\ge1$ is equivalent,
up to its constant, to an absolute bound
$D(G)\le C'(V(G)+V(G)^3)$ for all graphs.
\end{proposition}
\begin{proof}
The second bound gives the first with constant $2C'$. Conversely, deficiency
and variance are additive under disjoint unions: the matching distribution
of a disjoint union is the product of its component distributions.
If $0<V(G)<1$, take $k=\lceil1/V(G)\rceil$ disjoint copies of $G$.
Their total variance lies in $[1,2)$, and the assumed bound gives
\[
 kD(G)\le C(kV(G))^3,\qquad
 D(G)\le Ck^2V(G)^3\le4CV(G).
\]
For $V(G)\ge1$ the assumed bound already suffices. If $V(G)=0$, the graph
is edgeless: any edge would give both the empty matching and a single-edge
matching positive probability. Thus $D(G)=0$ in the remaining case.
Combining the three cases gives the global estimate with $C'=4C$.
\end{proof}

\section{Alternating paths and monomer probabilities}
For a path $P$ in $G$, define
\[
 q_G(P)=\frac{Z(G-\operatorname{Vert}(P))}{Z(G)}.
\]
Paths are simple and identified with their reversals. Odd paths have positive
odd length; even paths in sums below have positive even length.
For distinct vertices $u,v$, put
\[
 p_v=\frac{Z(G-v)}{Z(G)},\quad
 w_{uv}=\frac{Z(G-u-v)}{Z(G)},\quad
 h_v=\mu(G)-\mu(G-v).
\]
If $I_v$ is the indicator that $v$ is unmatched, then
$p_v=\E I_v$ and $w_{uv}=\E(I_uI_v)$. Every $p_v$ is positive. If $uv$ is an
edge, the operation of adjoining $uv$ is a bijection from matchings of
$G-u-v$ to matchings containing $uv$, so also
\begin{equation}\label{edgeprob}
 w_{uv}=\PP(uv\in M).
\end{equation}
Write $c^+_{uv}$ and $c^-_{uv}$ for the sums of $q_G(P)^2$ over, respectively,
odd and positive even paths with endpoints $u,v$.
\begin{lemma}\label{paths}
The following identities hold:
\begin{align}
 V(G)&=\sum_{P\text{ odd}}q_G(P)^2,\label{oddvar}\\
 w_{uv}-p_up_v&=c^+_{uv}-c^-_{uv},\label{cov}\\
 p_vh_v&=\sum_{\substack{P\text{ odd}\\v\text{ endpoint}}}q_G(P)^2,\label{rootodd}\\
 p_v(1-p_v-h_v)&=\sum_{\substack{P\text{ positive even}\\v\text{ endpoint}}}q_G(P)^2.\label{rooteven}
\end{align}
In particular, $0\le h_v\le1-p_v$ and $\sum_vp_vh_v=2V(G)$.
\end{lemma}
\begin{proof}
Let $M_1,M_2$ be independent uniform matchings. Their multiset union consists
of alternating paths, alternating even cycles, doubled edges and isolated
vertices. Conditional on this union, each nontrivial path and each cycle
has two equiprobable color assignments, independently of the others.
Doubled edges have fixed assignments. For a specified positive-length path
$P$, either assignment fixes the two matchings on its vertices, and outside
those vertices the matchings are arbitrary. Therefore the probability that
$P$ is a component of the union is $2q_G(P)^2$.

Set $\Delta X=|M_1|-|M_2|$ and
$\Delta I_v=I_v(M_1)-I_v(M_2)$. Only odd path components contribute to
$\Delta X$. Each contributes an independent symmetric sign, giving
$2V(G)=\E(\Delta X)^2=\E(\text{number of odd path components})$.
This proves \eqref{oddvar}.
The difference $\Delta I_v$ is nonzero precisely at endpoints of path
components. At the two endpoints of an odd path these differences have the
same sign, and at those of an even path they have opposite signs.
Different components have zero expected product. Thus
\[
 \Cov(I_u,I_v)=\tfrac12\E(\Delta I_u\Delta I_v)=c^+_{uv}-c^-_{uv},
\]
which is \eqref{cov}.
An odd component with endpoint $v$ contributes $-1$ to
$\Delta X\Delta I_v$; all other contributions have mean zero. Consequently
\[
 \Cov(|M|,I_v)=-\sum_{P\text{ odd},\ v\text{ endpoint}}q_G(P)^2.
\]
Conditional on $I_v=1$, the matching is uniform in $G-v$, so the same
covariance equals $p_v(\mu(G-v)-\mu(G))=-p_vh_v$.
Finally, $\Var(I_v)=\frac12\E(\Delta I_v)^2$ is the sum over all positive
paths with endpoint $v$. Subtraction proves \eqref{rooteven}.
Nonnegativity gives the bounds on $h_v$, and summing \eqref{rootodd}
counts each odd path twice.
\end{proof}

\section{Deleting one vertex}
The next bound will permit the use of \eqref{oddvar} in a smaller graph
without losing control of the ambient variance.
\begin{lemma}\label{deletion}
For every graph $G$ and vertex $v$,
\[ |V(G)-V(G-v)|\le\tfrac14. \]
The same inequality holds when matchings in both graphs are sampled with
weight $z^{|M|}$, for any common activity $z>0$.
\end{lemma}
\begin{proof}
Let $Z_H(z)=\sum_M z^{|M|}$ and use $\mu_H(z),V_H(z)$ for the corresponding
mean and variance. With $\partial=z\,d/dz$,
\[
 \partial\log Z_H(z)=\mu_H(z),\qquad \partial\mu_H(z)=V_H(z).
\]
Put $p(z)=Z_{G-v}(z)/Z_G(z)$ and
$h(z)=\mu_G(z)-\mu_{G-v}(z)$. Then
$h=-\partial\log p$ and $\partial h=V_G(z)-V_{G-v}(z)$.

We obtain a useful positive representation of $p$ directly. The matching
recurrence at a vertex $x$ of $H$ gives
\begin{equation}\label{recurrence}
 \frac{Z_{H-x}(z)}{Z_H(z)}=
 \left(1+z\sum_{y\in N_H(x)}
       \frac{Z_{H-x-y}(z)}{Z_{H-x}(z)}\right)^{-1}.
\end{equation}
Construct the rooted tree $T=T(G,v)$ whose vertices are simple paths
starting at $v$, with adjacency defined by extending a path by one vertex.
Its root $r$ is the length-zero path. The branch starting through $u$ is
$T(G-v,u)$. Induction using \eqref{recurrence} and factorization over tree
branches proves
$p(z)=Z_{T-r}(z)/Z_T(z)$: both root ratios obey the same recurrence, and the
single-vertex ratio is $1$.

Let $A$ be the adjacency matrix of $T$. A Schur complement at the root
shows that the root entry of $(I+i\sqrt z A)^{-1}$ obeys the same recurrence.
Indeed, for branch matrices $A_j$ and branch roots $r_j$, it equals
\[
 \left(1+z\sum_j[(I+i\sqrt z A_j)^{-1}]_{r_jr_j}\right)^{-1}.
\]
These inverses exist because $A$ and the $A_j$ are real symmetric.
Induction therefore identifies this entry with $p(z)$. Choose a real
orthonormal eigenbasis of $A$, write its eigenvalues as $\theta_j$, and let
$a_j$ be the squared root coordinates of the eigenvectors. Thus
$a_j\ge0$ and $\sum_j a_j=1$. Taking real parts of the spectral decomposition
gives, with $\lambda_j=\theta_j^2$,
\begin{equation}\label{mixture}
 p(z)=\sum_j\frac{a_j}{1+z\lambda_j}.
\end{equation}
Define
\[
 \alpha_j=\frac{a_j/(1+z\lambda_j)}{p(z)},\qquad
 r_j=\frac{z\lambda_j}{1+z\lambda_j}.
\]
The $\alpha_j$ are probabilities and $0\le r_j\le1$. Differentiating
\eqref{mixture} yields
\[
 h=\sum_j\alpha_jr_j,\quad
 \partial\alpha_j=\alpha_j(h-r_j),\quad
 \partial r_j=r_j(1-r_j).
\]
Consequently,
\[
 \partial h=h+h^2-2\sum_j\alpha_jr_j^2
 =h(1-h)-2\Var_\alpha(r).
\]
Since $r_j^2\le r_j$, its variance lies between $0$ and $h(1-h)$.
It follows that $|\partial h|\le h(1-h)\le1/4$, as required.
\end{proof}
\begin{remark}
The constant $1/4$ in Lemma~\ref{deletion} is attained when $G=K_2$:
the matching-size variance is $1/4$, and deleting a vertex leaves variance
zero. Deletion need not decrease variance. For the two-edge star,
$V(K_{1,2})=2/9$, whereas deleting a leaf leaves $K_2$ with variance $1/4$.
Thus the sign of the difference cannot be fixed, even for trees.
\end{remark}
\begin{lemma}\label{truncation}
For every vertex $v$,
\[
 h_v\ge1-p_v(1+2V(G-v))\ge1-(\tfrac32+2V(G))p_v.
\]
\end{lemma}
\begin{proof}
Deleting endpoint $v$ from a positive even path $P$ produces an odd path
$Q$ in $G-v$, and $q_G(P)=p_vq_{G-v}(Q)$. Each unoriented $Q$ has at most
two preimages, obtained by adjoining $v$ at one of its endpoints.
Equations \eqref{oddvar} and \eqref{rooteven} give
\[
 p_v(1-p_v-h_v)\le2p_v^2V(G-v).
\]
Divide by $p_v>0$ and apply Lemma~\ref{deletion}.
\end{proof}

\section{A monomer partition and the deficiency bound}
The first inequality in the next lemma is Kahn's fixed-matching bound
\cite[Lemma 5.1]{Kahn}. Its short conditioning proof is included. The
second inequality also follows from his Corollary 4.3; the path proof below
keeps the argument within the identities already established here.
\begin{lemma}\label{fixed}
For every fixed matching $J$ in $G$,
\[
 \sum_{uv\in J}w_{uv}\le2V(G),\qquad
 \sum_{uv\in J}p_up_v\le4V(G).
\]
\end{lemma}
\begin{proof}
Condition on the exact outside matching $R=M\setminus J$. An edge of $J$
is available if neither endpoint meets $R$. Every subset of available
edges is an equally likely completion, because $J$ is a matching.
If $A(R)$ is their number, then
$|M|\mid R\sim |R|+\operatorname{Bin}(A(R),1/2)$, whence
$V(G)\ge\E A(R)/4$.
An edge $uv\in J$ is available exactly when it is selected or both endpoints
are unmatched. Both disjoint events have probability $w_{uv}$, so
$\E A(R)=2\sum_{uv\in J}w_{uv}$.

By \eqref{cov}, $p_up_v\le w_{uv}+c^-_{uv}$. To bound the even-path terms,
orient each edge of $J$ once and for all. For an even path with endpoints
forming an oriented edge $u\to v$ in $J$, delete $v$. The resulting path
$Q$ is odd and $q_G(P)\le q_G(Q)$, since every matching avoiding $\operatorname{Vert}(P)$
also avoids $\operatorname{Vert}(Q)$. For a given unoriented $Q$, choose which endpoint is
$u$. Its partner $v$ is forced by $J$, and the only possible preimage
appends $v$ to the other endpoint of $Q$. There are at most two such
choices. Hence
$\sum_{uv\in J}c^-_{uv}\le2\sum_{Q\text{ odd}}q_G(Q)^2=2V(G)$.
Combining the two estimates proves the second assertion.
\end{proof}
\begin{lemma}\label{internal}
For any vertex set $S$, let $a(S)=\sum_{v\in S}p_v$. Then
\[
 \E|M\cap E(G[S])|\le\tfrac12a(S)^2+V(G).
\]
\end{lemma}
\begin{proof}
Equations \eqref{edgeprob} and \eqref{cov} give
$w_{uv}\le p_up_v+c^+_{uv}$ for every edge. The sum of $p_up_v$ over edges
in $S$ is at most $a(S)^2/2$. In the remaining sum each odd path is counted
at most once, since it has a unique pair of endpoints. Its total is at most
$V(G)$ by \eqref{oddvar}.
\end{proof}
The set of high-probability vertices can be arbitrarily large: isolated
vertices all have monomer probability one. The appropriate quantity to
control is its matching number, as supplied by Lemma~\ref{fixed}.
\begin{theorem}\label{main}
Every finite simple graph satisfies
\begin{equation}\label{bound}
 D(G)\le41V(G)+104V(G)^2+64V(G)^3\le116(V(G)+V(G)^3).
\end{equation}
In particular, $D(G)\le209\sigma(G)^6$ if $V(G)\ge1$. More generally, for
$\sigma(G)\ge c>0$,
\[
 D(G)\le(41c^{-4}+104c^{-2}+64)\sigma(G)^6.
\]
\end{theorem}
\begin{proof}
Write $V=V(G)$ and set $B=3/2+2V$, $\tau=1/(2B)$. Partition the vertices as
\[
 L=\{v:p_v\le\tau\},\qquad H=\operatorname{Vert}(G)\setminus L,
 \qquad A=\sum_{v\in L}p_v.
\]
By
Lemma~\ref{truncation}, $h_v\ge1/2$ on $L$. Lemma~\ref{paths} therefore gives
\begin{equation}\label{mass}
 A\le2\sum_{v\in L}p_vh_v\le4V.
\end{equation}
Take a maximum matching $J$ in $G[H]$. Its endpoints have ambient monomer
probability exceeding $\tau$, so Lemma~\ref{fixed} implies
\begin{equation}\label{high}
 \tau^2\nu(G[H])\le\sum_{uv\in J}p_up_v\le4V,
 \qquad \nu(G[H])\le16B^2V.
\end{equation}
All probabilities here are those of $G$, not of $G[H]$.
Write $M_{LL},M_{LH},M_{HH}$ for matching edges in the two parts and across
them. Lemma~\ref{internal} and \eqref{mass} give
\begin{equation}\label{low}
 \E|M_{LL}|\le8V^2+V.
\end{equation}
Every matching has at most $|L|$ edges not entirely in $H$, hence
$\nu(G)\le|L|+\nu(G[H])$. Counting covered vertices in $L$ also gives
\[
 |L|-A=2\E|M_{LL}|+\E|M_{LH}|,
\]
and therefore
\[
 \mu(G)=|L|-A-\E|M_{LL}|+\E|M_{HH}|.
\]
Subtracting and using \eqref{mass}--\eqref{low},
\begin{align*}
 D(G)&\le A+\E|M_{LL}|+\nu(G[H])\\
 &\le4V+(8V^2+V)+16(3/2+2V)^2V\\
 &=41V+104V^2+64V^3.
\end{align*}
The inequality $2V^2\le V+V^3$ gives the second bound in \eqref{bound}.
If $V\ge c^2$, then $V\le c^{-4}V^3$ and $V^2\le c^{-2}V^3$, giving the
last assertion. No division by $V$ occurred, so edgeless graphs are included.
\end{proof}

\section{A connected bipartite sharpness family}
We give a quantitative construction to locate the optimal exponent within
a more restricted class than required in Conjecture~\ref{conj}.
\subsection{A one-dimensional variance estimate}
\begin{lemma}\label{birth}
Suppose $X$ is supported on $\{0,\ldots,N\}$ with positive probabilities
$p_0,\ldots,p_N$, and set
$B(r)=(r+1)p_{r+1}/p_r$ for $r<N$, $B(N)=0$.
If $B$ is nonincreasing, then $\Var X\le\E X$.
If also $|B(r)-B(s)|\le L|r-s|$, then
$\Var X\ge\E X/(1+L)$.
\end{lemma}
\begin{proof}
Changing index in finite sums yields $\E B(X)=\E X$ and
$\E[X B(X)]=\E[X(X-1)]$, so
$\Var X=\E X+\Cov(X,B(X))$.
For an independent copy $X'$,
\[
 \Cov(X,B(X))=\tfrac12\E[(X-X')(B(X)-B(X'))].
\]
Monotonicity makes this nonpositive, and the Lipschitz condition bounds
it below by $-L\Var X$. Rearrangement proves both assertions.
\end{proof}
Fix $b\ge1$. In a uniform matching of $K_{b,b+d}$, let $R_d$ count unmatched
vertices in the part of size $b$, and let $r_d=\E R_d$, $v_d=\Var R_d$.
Denote the matching count by $Z_b(d)$, with $Z_0(d)=1$.
\begin{lemma}\label{complete}
For $d\ge0$, put $L_d=(b+d+1)/(d+1)^2$. Then
\begin{align}
 \frac{r_d}{1+L_d}\le v_d&\le r_d,\label{rv}\\
 \frac{b}{d+2+b/(d+1)}\le r_d&\le\frac{b}{d+1}.\label{rbound}
\end{align}
For $d\ge1$,
\begin{equation}\label{diff}
 r_{d-1}-r_d=\frac{v_d}{d+r_d}\in[0,1].
\end{equation}
Moreover, $h_d=Z_b(d-1)/Z_b(d)$ is nondecreasing in $d\ge1$ and
\begin{equation}\label{ratio}
 h_d=\frac{d+r_d}{b+d}=\frac1{1+r_{d-1}}.
\end{equation}
\end{lemma}
\begin{proof}
The number of matchings with $R_d=r$ is
\[
 a_r(d)=\frac{b!(b+d)!}{r!(b-r)!(d+r)!},\qquad 0\le r\le b.
\]
Its birth function is $B_d(r)=(b-r)/(d+r+1)$. This is decreasing, and
for $r<b$ its consecutive decrement is
$(b+d+1)/((d+r+1)(d+r+2))\le L_d$.
The same formula at $r=b-1$ includes the endpoint $B_d(b)=0$.
Lemma~\ref{birth} proves \eqref{rv}, and $r_d=\E B_d(R_d)\le b/(d+1)$.
Alternatively changing index gives
\[
 \E[R_d(d+R_d)]=b-r_d,
 \qquad b=(d+1)r_d+r_d^2+v_d.
\]
Use $v_d\le r_d$ and $r_d\le b/(d+1)$ on the right to obtain the lower
bound in \eqref{rbound}.
For $d\ge1$, $a_r(d-1)/a_r(d)=(d+r)/(b+d)$. Normalizing shows that the
law at $d-1$ is the law at $d$ tilted by $(d+R_d)/(d+r_d)$.
Its mean differs by $v_d/(d+r_d)$, proving \eqref{diff}.
The same coefficient identity proves the first expression in \eqref{ratio}.
For the second, delete a specified vertex in the larger part of $K_{b,b+d}$.
The matching recurrence gives
\[
 Z_b(d)=Z_b(d-1)+bZ_{b-1}(d).
\]
In $K_{b,b+d-1}$ a specified small-part vertex is unmatched with probability
$r_{d-1}/b$, giving $Z_{b-1}(d)/Z_b(d-1)=r_{d-1}/b$.
Thus $Z_b(d)/Z_b(d-1)=1+r_{d-1}$.
Finally \eqref{diff} says $r_d$ is nonincreasing, so $h_d$ is nondecreasing.
\end{proof}
\subsection{Joining two imbalanced complete bipartite graphs}
Take two disjoint copies with parts $(U_1,W_1)$ and $(U_2,W_2)$ of
$K_{b,b+s}$, and add $s$ disjoint edges between $W_1$ and $W_2$.
Call the resulting graph $G_{b,s}$. For $b,s\ge1$ it is connected and
bipartite, with bipartition $(U_1\cup W_2,U_2\cup W_1)$.
Figure~\ref{fig:join} shows the four vertex classes.
Selecting all joining edges leaves a $K_{b,b}$ in each copy, giving a perfect
matching and $\nu(G_{b,s})=2b+s$.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[every node/.style={font=\small}]
\node[draw,rounded corners,minimum width=23mm,minimum height=10mm] (u1) at (0,1.1) {$U_1$: $b$};
\node[draw,rounded corners,minimum width=23mm,minimum height=10mm] (w1) at (5,1.1) {$W_1$: $b+s$};
\node[draw,rounded corners,minimum width=23mm,minimum height=10mm] (u2) at (0,-1.1) {$U_2$: $b$};
\node[draw,rounded corners,minimum width=23mm,minimum height=10mm] (w2) at (5,-1.1) {$W_2$: $b+s$};
\draw[thick] (u1)--node[above]{all $b(b+s)$ edges}(w1);
\draw[thick] (u2)--node[below]{all $b(b+s)$ edges}(w2);
\draw[thick,dashed] (w1)--node[right,align=left]{$s$ disjoint\\joining edges}(w2);
\end{tikzpicture}
\caption{The graph $G_{b,s}$. The boxes represent vertex classes, not single
vertices. Its bipartition is $(U_1\cup W_2,U_2\cup W_1)$.}
\label{fig:join}
\end{figure}
\begin{proposition}\label{joined}
Put $A=sh_s^2$, with $h_s$ from \eqref{ratio}. Then
\begin{align*}
 s-A&\le D(G_{b,s})\le s+\frac{2b}{s+1}+A,\\
 V(G_{b,s})&\le\frac{2b}{s+1}+3A.
\end{align*}
If $K$ counts selected joining edges and $f(k)=k-2r_{s-k}$, then
\begin{equation}\label{total}
 V(G_{b,s})=2\E v_{s-K}+\Var(f(K)),\qquad
 \Var K\le\E K\le A.
\end{equation}
\end{proposition}
\begin{proof}
Conditional on an exact set of $k$ joining edges, the residual matching
is a pair of independent uniform matchings of $K_{b,b+s-k}$. This conditional
law depends only on $k$, so it remains a product law conditional on $K=k$.
Moreover,
\[
 \PP(K=k)\ \propto\ \binom sk Z_b(s-k)^2.
\]
Its birth function is $(s-k)h_{s-k}^2$ for $k<s$, and zero at $k=s$.
It is nonincreasing by Lemma~\ref{complete}; Lemma~\ref{birth} gives
$\Var K\le\E K\le sh_s^2=A$.
Let $R_1,R_2$ count unmatched vertices in $U_1,U_2$. Since
$|M|=2b+K-R_1-R_2$,
\[
 D=s-\E K+2\E r_{s-K}.
\]
By \eqref{diff}, $r_s\le r_{s-k}\le r_s+k$, giving the asserted deficiency
bounds using \eqref{rbound}.
Conditional variance gives the equality in \eqref{total}.
Also \eqref{diff} implies
$f(k+1)-f(k)=1-2(r_{s-k-1}-r_{s-k})\in[-1,1]$.
Thus $f$ is 1-Lipschitz and, using an independent copy of $K$,
$\Var(f(K))\le\Var K$.
By \eqref{rv}, the right side of \eqref{total} is at most
$2\E r_{s-K}+\Var K\le2r_s+3\E K$, proving the variance bound.
\end{proof}
\begin{theorem}\label{sharp}
For integers $t\ge2$, let $G_t=G_{t^4,t^3}$. These connected simple bipartite
graphs have perfect matchings and satisfy
\[
 t^3-t\le D(G_t)\le t^3+3t,\qquad
 \frac t6\le V(G_t)\le5t.
\]
Consequently $D(G_t)=\Theta(V(G_t)^3)=\Theta(\sigma(G_t)^6)$.
No exponent smaller than six suffices even within this graph class.
\end{theorem}
\begin{proof}
Set $b=t^4$, $s=t^3$. We have $r_s\le t$, and
\[
 h_s=\frac{s+r_s}{b+s}\le\frac{t^3+t}{t^4+t^3}\le\frac1t.
\]
Hence $A=sh_s^2\le t$, and Proposition~\ref{joined} yields the deficiency
bounds and $V(G_t)\le5t$.
For the lower bound, $\E K\le t$ gives
$\PP(K\le s/2)\ge1-2/t^2\ge1/2$.
On this event $d=s-K$ lies in $[s/2,s]$. Lemma~\ref{complete} gives
\[
 r_d\ge\frac{t^4}{t^3+2+2t}\ge\frac t2,
 \qquad
 L_d\le\frac{4(t^4+t^3+1)}{t^6}\le\frac{25}{16}<2.
\]
Here $t^3\ge2+2t$ for $t\ge2$, and the upper bound on $L_d$ decreases
with $t$. Thus $v_d\ge r_d/(1+L_d)\ge t/6$.
Equation \eqref{total} implies
$V(G_t)\ge2\PP(K\le s/2)t/6\ge t/6$.
For fixed $\alpha<6$ these estimates give
$D(G_t)/\sigma(G_t)^\alpha=\Theta(t^{3-\alpha/2})\to\infty$.
\end{proof}
\section{Concluding remarks}
The lower-order term in \eqref{bound} is necessary by the star calculation
\eqref{star}. The constants have not been optimized: the argument uses
coarse path multiplicities and a fixed probability threshold.
The theorem establishes the exponent in Kahn's conjecture and the
bipartite construction establishes its sharpness under connectivity and
perfect-matching restrictions. It does not assert an analogous cubic bound
for arbitrary matching activities; only the vertex-deletion lemma was
proved in that generality.

\end{document}